%% file: paper.tex
\documentclass[11pt]{article}
\usepackage[hmargin=24mm,vmargin=19.8mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Finite-pulse discrimination of spectral twins: matched correlation orders and readout-limited precision}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\href{https://orcid.org/0009-0004-1291-515X}{ORCID 0009-0004-1291-515X}}
\date{24 December 2026 \quad (Rev.\ 7, AI and citation clarification, 27 December 2026)}
\begin{document}
\maketitle
\begin{abstract}
We construct a weak quartic oscillator and a calibrated harmonic oscillator with exactly identical vacuum two-point functions at every time, for a common ground-relative energy cutoff. A real, finite-duration resonant drive followed by a single ground-return measurement separates them. With fixed sufficiently small pulse area, allowing duration of order the reciprocal anharmonicity gives an order-one contrast as the interaction vanishes. For durations \(g^{-2/3}\ll T\ll g^{-1}\), the contrast in the stated protocol is of order \((gT)^2\) and the sharp independent-trial requirement is of order \((gT)^{-4}\). The proof keeps the time ordering, controls the counterrotating drive, and gives a phase-resolved fourth-order path formula. We then remove the energy cutoff and prove a persistent limiting contrast under the actual linear force against a Gaussian reference with the full matched spectral measure. The finer vanishing-signal trial rate is retained only for the truncated comparison. For the full spectral twin, two proportional pulse amplitudes remove the unknown absolute gain. We obtain a sharp relative-amplitude calibration threshold, an exact alias beyond it, and a matching weak-area trial cost from the true rare return failures. With unknown fixed affine detector offset and contrast in the resolved-pulse regime, four exact probability settings are necessary for deterministic decisions and sufficient, and we obtain the sharp inverse-twelfth-power independent trial budget even with adaptive randomized amplitude choice. Three privately randomized exact readings have sharp worst-case error order given by the maximum Lebesgue fraction of the allowed squared-gain set in an interval of width \(\kappa^2\), uniformly for arbitrary varying Borel gain priors in a fixed positive compact range. For every fixed positive-measure gain set the error tends to one half, whereas arbitrary null-measure sets (even uncountable) permit exact zero error. A shrinking gain interval permits vanishing error exactly when its width is little-oh of \(\kappa^2\). Two readings never attain fixed error below one half in the weak-area limit.
 We further construct a separate fixed two-qutrit coupled system with identical complete non-time-ordered vacuum correlations through seventh order, but exact eighth-order distinction, no added spectator, and common bounded drive. A finite pulse with phase-sensitive local readout has optimal independent-call cost of order the inverse eighth power of weak area, while a specified echo ground-return bit costs the inverse fourteenth power. The different rates show why the correlation matching depth is not by itself the observation cost.
\end{abstract}

\section{An exact spectral twin}
Nonlinear vibrational spectroscopy is sensitive to anharmonic transitions that need not be resolved by linear absorption \cite{spec}. Here we ask a stricter model-identification question: what can a finite coherent pulse decide when \emph{all} recorded two-point spectral data coincide, and how does the acquisition duration scale as the interaction weakens?

Consider
\[
 H_g=(p^2+x^2)/2+g x^4,\qquad g\ge0,
\]
on \(L^2(\mathbb R)\), in oscillator units. Write \(E_n(g),|n_g\rangle\) for its increasing levels, with chosen real phases. Fix the ground-relative energy cutoff \(5/2\) for every model and define \(X_g=P_g x P_g\), with \(P_g\) the projection below this cutoff. For small \(g\) it retains exactly levels \(0,1,2\). Parity makes every diagonal position entry and the \(0,2\) entry zero. Let \(q_g=\langle0_g|x|1_g\rangle\), \(w_g=\langle1_g|x|2_g\rangle\), with positive phases for both, and define \(\omega_g=E_1-E_0\) and \(\Delta_g=(E_2-E_1)-\omega_g\).

The harmonic comparator is the oscillator of frequency \(\omega_g\) with position observable \(q_g(a+a^\dagger)\) compressed by the same relative energy budget. Its first two links are \(q_g,\sqrt2q_g\). Both vacuum Wightman functions, at arbitrary real times, are precisely \(q_g^2\exp[-i\omega_g(t-t')]\); their densities of recorded vacuum spectral lines agree exactly. This is an actual finite comparison, not an assumption about generic nonlinear and linear spectra. The uncompressed position of the quartic oscillator would involve further spectral lines, and our drives act with the declared compressed observable. We do not infer that such a cutoff is automatic for an ordinary force in the full oscillator.

The perturbative parameters needed below are
\begin{equation}\label{eq:param}
 q_g=1/\sqrt2+O(g),\quad w_g=1+O(g),\quad
 \omega_g=1+3g+O(g^2),\quad\Delta_g=3g+O(g^2).
\end{equation}
To verify the errors with an unbounded quartic perturbation, min--max from \(H_g\ge H_0\) and fixed finite harmonic trial subspaces gives \(E_n(g)=E_n(0)+O(g)\) for the first four levels, so the gaps stay open. For each retained harmonic eigenstate \(\varphi_n\), choose the finite harmonic expansion \(\chi_n\) orthogonal to \(\varphi_n\) solving \((H_0-E_n(0))\chi_n=-(x^4-\langle x^4\rangle_n)\varphi_n\). The quasimode \(\varphi_n+g\chi_n\) has a residual \(O(g^2)\) at \(E_n(0)+g\langle x^4\rangle_n\). The spectral theorem and the gap give an eigenvalue error \(O(g^2)\); the part of the quasimode off that eigenstate is \(O(g^2)\) also in the \(H_g^{1/2}\) norm, since \(E/(E-E_{\rm trial})^2\) is bounded away from the isolated level. Normalization and \(x^2/2\le H_g\) yield the matrix-entry estimates. Finally \(\langle x^4\rangle_n=3(2n^2+2n+1)/4\) gives the gaps in \eqref{eq:param}. No power-series convergence in \(g\) is assumed.

\section{A spectrally filtered bounded comparison}
Fix a nonnegative smooth even envelope \(f\) of compact support, of integral one and positive on some open interval. Use \(h(v)=\int f(s)\cos(vs)ds\). Applied to the compressed Heisenberg observable in either model, the real window \(2f(t/T)\cos(\omega_g t)/T\) defines a Hermitian integrated observable. Its two adjacent links are
\[
 u=q_g[1+h(2\omega_g T)],\qquad
 v=w_g[h(\Delta_g T)+h((2\omega_g+\Delta_g)T)]
\]
in the nonlinear model, and \(u,\sqrt2u\) in the comparator. Thus the fourth-cumulant difference in the vacuum is \(u^2(v^2-2u^2)\) (square the two three-by-three matrices). The truncated harmonic fourth cumulant is exactly zero, even though its truncated law is not a Gaussian at arbitrary moments.

The bounded binary effect \((I+\cos A)/2\) of this integrated observable has vacuum probability
\[
 P(u,v)=1-\frac{u^2}{2}\,
             \frac{1-\cos\sqrt{u^2+v^2}}{u^2+v^2}.
\]
This follows from \(A^3=(u^2+v^2)A\). If \(T\to\infty\), \(g\downarrow0\), \(gT\to\xi\), then \(u\to1/\sqrt2\) and \(v\to h(3\xi)\), with \(h(\infty)=0\). The comparator's second link tends to one. For every nonzero \(\xi\), the Fourier contrast satisfies \(|h(3\xi)|<1\), by the positive interval of the envelope or by decay at infinity. The ratio \((1-\cos\sqrt{s})/s\) is strictly decreasing for \(0<\sqrt{s}<\pi\), so this test has nonzero limiting separation. It vanishes at \(\xi=0\). This is an observable-level comparison, not a construction of the actual time-ordered exponential of a driven Hamiltonian. We now give a protocol that uses the latter instead.

\section{A real pulse and ground-return bit}
Fix a sufficiently small positive pulse area \(\kappa\), independent of \(g,T\). On the specified three-level space, apply the true drive
\[
 H(t)=H_g+2\kappa T^{-1} f(t/T)\cos(\omega_g t)X_g
\]
(and the corresponding compressed calibrated comparator). Prepare the vacuum before the support and test at the end whether the system returned to it. The envelope, carrier and area are common to both models. Free evolution thereafter does not change this probability.
\begin{theorem}\label{thm:main}
With this pulse and return bit, as \(g\downarrow0,\ T\to\infty\), every path \(gT\to\xi\in(0,\infty]\) has a limiting contrast bounded away from zero. On paths \(gT\to0\) it vanishes. In the intermediate regime \(g^{-2/3}\ll T\ll g^{-1}\), its magnitude is \(\Theta((gT)^2)\). At any fixed two-sided error probability strictly less than \(1/2\), the required number of independent trials of this known two-model return experiment is then \(\Theta((gT)^{-4})\).
\end{theorem}

\par\medskip\noindent\textbf{Controlled rotating-wave approximation.}\par
In interaction time \(s=t/T\), every adjacent entry consists of a resonant term and one counterrotating term. The \(0,1\) resonant phase is constant; the \(1,2\) resonant phase is \(\exp(i\Delta_g T s)\) on excitation (the convention for its sign is immaterial). The fast frequencies are \(2\omega_g T\) and \((2\omega_g+\Delta_g)T\). Integrate the fast generator from before the pulse to \(s\): its primitive is uniformly \(O(1/T)\) by integration by parts against the smooth compact envelope. In Duhamel's expression for the difference of the exact and resonant propagators, integrate by parts with that primitive. Endpoint and remaining integral terms cost at most a constant times \(1/T\), since the exact and comparison generators have uniformly bounded \(L^1\) norm; derivatives of the slowly or rapidly varying phases are not needed. This proves the estimate uniformly even when \(\Delta_g T\) grows. Replacing the resonant link strengths by \(q=1/\sqrt2,w=1\) costs \(O(g)\) in the propagators by \eqref{eq:param}.

It remains to analyze the exact time-ordered rotating-wave generator \(\kappa f(s)M_\delta(s)\) with \(\delta=\Delta_g T\) and
\[
 M_\delta(s)=q(|1\rangle\langle0|+\text{h.c.})+
 w(e^{i\delta s}|2\rangle\langle1|+\text{h.c.}).
\]
The comparator uses \(\delta=0\). Adding the previous estimates, true return probabilities differ from those of these limiting-strength rotating-wave models by \(O(g+1/T)\).

\par\medskip\noindent\textbf{The fourth-order path and uniform error.}\par
Denote the rotating-wave return probability by \(p_\delta\). The Dyson series for the return amplitude has only even powers of \(\kappa\), since the generator changes parity. The second-order term is \(-\kappa^2 q^2/2\). There are only two fourth-order paths: \(0,1,0,1,0\), independent of \(\delta\), and \(0,1,2,1,0\) with phase \(e^{-i\delta(s_3-s_2)}\) in the ordered integral. Hence
\begin{align}
 p_0-p_\delta &=2\kappa^4 q^2 w^2 I(\delta)+R_\kappa(\delta),\\
 I(\delta)&=\int_{s_1<s_2<s_3<s_4}\prod_{j=1}^4 f(s_j)
             [1-\cos(\delta(s_3-s_2))]\,d^4s .
\end{align}
The integral is strictly positive for every \(\delta\ne0\), tends to \(1/24\) at infinity by the Riemann--Lebesgue lemma, and has a strictly positive quadratic coefficient at zero by the envelope's positive interval. In particular \(I(\delta)\asymp\min(\delta^2,1)\).

Uniformity of the error in \(\delta\) matters for the small-separation regime. The \(n\)-th Dyson term is bounded by \(\kappa^n C^n/n!\), uniformly. Two derivatives in \(\delta\) cost at most \(C_f n^2\) times such a bound, because the time variables all lie on a fixed compact support. The same factorial control applies to the return probability, the product of amplitude and conjugate amplitude. Thus the remainder after order four is \(O(\kappa^6)\) in value and second derivative, uniformly in \(\delta\). Also \(p_{-\delta}(\kappa)=p_\delta(-\kappa)=p_\delta(\kappa)\), by complex conjugation and grading parity. The subtracted remainder and its first derivative vanish at zero. Taylor's integral formula for \(|\delta|\le1\) and the plain remainder for \(|\delta|\ge1\) therefore give
\[
  |R_\kappa(\delta)|\le C_f\kappa^6\min(\delta^2,1).
\]
Taking a fixed sufficiently small \(\kappa>0\) proves \(p_0-p_\delta\asymp\kappa^4\min(\delta^2,1)\). This estimate does not replace the ordered propagator by the exponential of an integrated observable.

\par\medskip\noindent\textbf{Time and trial consequences.}\par
For \(\delta\) converging to a nonzero finite value, continuity of the ordered propagator gives the strictly positive limit. For \(\delta\to\infty\), the same primitive argument as before decouples the second link. In that case the limiting nonlinear return is \(\cos^2(\kappa q)\), and the comparator return is \([(2+\cos(\sqrt3\kappa q))/3]^2\). Their difference is positive for sufficiently small fixed \(\kappa\). At \(\delta\to0\) the contrast vanishes. Finally in the intermediate regime \((g+1/T)=o((gT)^2)\), so the exact-return contrast is comparable to \((gT)^2\), proving the probability assertion. Both probabilities stay strictly within \((0,1)\) at the fixed \(\kappa\), since their common second-order loss is \(q^2\kappa^2\). The Bernoulli KL bound \(O((p_0-p_\delta)^2)\) on this compact interval gives a matching lower trial requirement by data processing to the final binary test; sample-mean concentration gives the upper. This proves Theorem~\ref{thm:main}. No trial lower bound for other pulse designs or observables is asserted.

\section{Removing the energy cutoff: the complete spectral twin}
We now change the physical assumption rather than the pulse: the interacting model is the full quartic oscillator on its infinite-dimensional space, driven by the actual \(x\), with no projection in the experiment. The earlier three-level statements remain valid under their earlier stated restriction. We prove a true full-space limiting contrast here; the finer shrinking-signal trial bound of Theorem~\ref{thm:main} is not imported.

Let \(\omega_n=E_n-E_0\), \(w_n=|\langle n_g|x|0_g\rangle|^2\), \(n\ge1\). In symmetric Fock space over the one-particle space with these countably many frequencies, take \(H_F=d\Gamma(\mathrm{diag}\,\omega_n)\), \(X_F=a(v)+a^\dagger(v)\) with \(v_n=\sqrt{w_n}\). Zero weights may be omitted. The frequencies have a positive minimum, \(\sum_n w_n=\langle0_g|x^2|0_g\rangle<\infty\), and the free vacuum two-point function is exactly
\[
 \langle0_g|x(t)x(t')|0_g\rangle
 =\sum_{n\ge1} w_n e^{-i\omega_n(t-t')}.
\]
Here the right-hand side is also the complete uncompressed spectral record of the interacting oscillator. Thus this reference is an actual stable Gaussian system with every spectral weight matched, not a harmonic line matched only in a low-energy sector. Give each system the same real force from the previous section, now multiplying \(x\) or \(X_F\), with the carrier \(\omega_g=\omega_1\).

\begin{theorem}
For \(g\downarrow0,\ T\to\infty,\ gT\to\xi\in[0,\infty]\), the actual untruncated position drive and the complete Gaussian spectral twin have a nonzero limiting ground-return contrast for every \(\xi>0\), including infinity, at a fixed sufficiently small positive pulse area. They have equal limiting return probabilities at \(\xi=0\). For \(\xi=\infty\) the respective limits are \(\cos^2(\kappa/\sqrt2)\) and \(\exp(-\kappa^2/2)\).
\end{theorem}

\par\medskip\noindent\textbf{The free response.}\par
The forced free field ends in a coherent state: in interaction time its squared displacement norm is
\[
 \kappa^2\sum_{n\ge1}w_n
 \left|h((\omega_n-\omega_1)T)+h((\omega_n+\omega_1)T)\right|^2.
\]
This follows from the Weyl displacement formula, first on finitely many modes, then by the \(\ell^2\) convergence of the displacements since the multipliers are bounded and \(\sum w_n<\infty\). The return probability is the exponential of minus this norm. The earlier quasimode argument applies to every fixed finite level and in particular gives \(w_1\to1/2\) and \(\sum_{n\ge2}w_n\to0\) from convergence of \(x|0_g\rangle\). As \(T\to\infty\) the free return therefore tends to \(e^{-\kappa^2/2}\) on every path in the theorem.

\par\medskip\noindent\textbf{True forced evolution and control of its tail.}\par
For fixed \(g,T\) the Hamiltonian with the real smooth time-dependent force is self-adjoint on the common \(H_g\) domain: \(x^2/2\le H_g\) gives the arbitrarily small relative operator bound of \(x\). Its graph-norm time dependence is smooth on the finite pulse interval. The standard common-domain evolution theorem \cite{kato} applies (one may add a common lower scalar bound on that interval to obtain uniformly equivalent graph norms). The resulting propagator allows Duhamel comparison against any finite-spectral-space trial evolution.

For the proof only let \(P_N(g)\) be the projection onto levels \(0,\ldots,N\), \(N\ge2\). For each fixed \(N\), the quasimode estimate from Section 1 gives \(x|n_g\rangle\to x\varphi_n\) in norm for all its basis vectors, where \(\varphi_n\) is harmonic. In particular the \(N\)-level truncation of the position matrix approaches the nearest-neighbor harmonic matrix with links \(q_n=\sqrt{(n+1)/2}\). Replace the compressed interaction-picture matrix by this tridiagonal one, but retain every exact energy phase of the quartic oscillator. The generator error is \(o_g(1)|f(s)|\) in norm at fixed \(N\), uniformly in phases and in \(T\); the propagator error is \(o_g(1)\). The leakage of the physical position out of \(P_N\), likewise with its phases, is zero in the harmonic limit on all levels except \(N\), where it has norm \(q_N\). For the true finite block its leakage on a state of last-coordinate amplitude \(c_N\) is at most \(q_N|c_N|+o_g(1)\) for fixed \(N\). This follows from the finite family of actual vector limits \(x|n_g\rangle\to x\varphi_n\) and convergence of the spectral projections on \(0,\ldots,N+1\); the exterior time-evolution phases are unitary and do not affect the bound.

There are at least \(N\) nearest-neighbor steps from the initial vacuum to the last level in that finite-order trial path. The rescaled trial generator has norm at most \(C\kappa\sqrt{N+1}|f(s)|\). Hence its Dyson expansion bounds the last-coordinate magnitude uniformly throughout the pulse by
\[
 b_N=\sum_{j\ge N}\frac{(C\kappa\sqrt{N+1})^j}{j!}.
\]
Duhamel's residual estimate for the full propagator versus the restricted one is therefore at most \(2\kappa(q_N b_N+o_g(1))\). The same bounds hold with partial pulse time. Since \(q_N b_N\to0\), the order of limits \(g\downarrow0\) at fixed \(N\) and then \(N\to\infty\) controls the actual full-space state. There is no physical projection or assumed fixed final excitation count.

\par\medskip\noindent\textbf{Limit of the real pulse.}\par
At each fixed \(N\), the fast-primitive argument of Section 3 removes the counterrotating generator. The remaining phase on link \(n\to n+1\) is
\[
 e^{i(E_{n+1}-E_n-\omega_1)Ts},\qquad
 E_{n+1}-E_n-\omega_1=3ng+O_n(g^2).
\]
The last expansion follows from the finite-index quasimodes as before. For finite \(\xi\) the limiting drive is the phased harmonic ladder with link \(q_n e^{i3n\xi s}\) at time \(s\), defined on finite ladders and then by the above uniform boundary bound for its vacuum response. For \(\xi=\infty\) all the nonfirst link frequencies diverge at fixed \(N\) and can be removed by the same fast-primitive estimate; the first link remains. The fixed-\(N\) then large-\(N\) argument yields the full return at the resolved limit \(\cos^2(\kappa/\sqrt2)\).

For finite \(\xi\), the vacuum amplitude of the limiting ladder admits the absolutely convergent Dyson expansion. A string of \(j\) nearest-neighbor steps starting from the vacuum has operator-norm product bounded by \(C^j\sqrt{j!}\) on the successively growing support, so the ordered coefficient is at most \((C\kappa)^j/\sqrt{j!}\). Two derivatives with respect to \(\delta=3\xi\) add at most a constant times \(j^4\), since a phase index on any length-\(j\) path is at most \(j\). These summable bounds justify removing the finite cutoff in the expansion and its two derivatives. Only the first three levels can enter a four-step return path. The fourth-order difference of return probabilities between \(\delta=0\) and \(\delta\) is therefore exactly \(2\kappa^4 q^2w^2 I(\delta)\) of Section 3. The same parity and complex-conjugation reasoning, now with those absolute derivative bounds, gives a uniform remainder \(O(\kappa^6\min(\delta^2,1))\).

At zero detuning the infinite limiting ladder is the usual harmonic quadrature \( (a+a^\dagger)/\sqrt2\), so its return is \(e^{-\kappa^2/2}\). The uniform positive fourth-order comparison proves the strict separation for every fixed \(\delta\ne0\) at sufficiently small fixed \(\kappa\), and the gap at infinity is also strictly positive since \(\log\cos z<-z^2/2\) for \(0<z<\pi/2\). This proves the theorem. In every fixed positive-\(\xi\) regime a fixed number of independent return tests suffices for fixed two-sided risk on the two known models. The iterated-cutoff proof gives no uniform small absolute error relative to \((gT)^2\) as \(gT\to0\), hence it does not establish the earlier three-level shrinking-signal trial power in the untruncated model.

\input{gain.tex}
\input{spampulse.tex}
\section{A fixed coupled dimer with a first differing eighth-order correlation}
The oscillator results concern a two-point twin. We now ask a separate question within one fixed finite resource contract: can exact matching extend beyond fourth order without adding an uncoupled degree of freedom, and does the first differing correlation order determine the trial cost of a real pulse? We retain the protocols and limitations of the oscillator sections. General input-output system identification distinguishes operational equivalence from mere reachability \cite{burgarth}; high-order quantum nonlinear spectroscopy likewise distinguishes correlation records from response functions built from nested commutators \cite{meinel}. The following example uses common bounded drive and two-site resource limits, and gives a direct finite-pulse witness and statistical converse rather than inferring response from the first differing correlation alone.

Let $A$ be the truncated qutrit lowering operator $A|1\rangle=|0\rangle$, $A|2\rangle=\sqrt2|1\rangle$, $A|0\rangle=0$. On exactly two qutrits put $A_1=A\otimes I$, $A_2=I\otimes A$, $N=A_1^\dagger A_1+A_2^\dagger A_2$, and
\[
 H_\lambda=2N+\tfrac14(A_1^\dagger A_2+A_2^\dagger A_1)+\lambda|22\rangle\langle22|,\quad
 O=A_1+A_1^\dagger+2(A_2+A_2^\dagger),\qquad 0\le\lambda\le1 .
\]
The comparison pair is $\lambda=0,1$. Both have the same local dimension three, two sites with one bond, hopping and a bounded two-site diagonal interaction, ground $|g\rangle=|00\rangle$ at zero, spectral gap $7/4$, $\|H_\lambda\|\le9$, and exactly the same physical drive $O$ with $\|O\|=3\sqrt3$. These are fixed finite-level systems, with no projection limit applied to an unbounded oscillator. The nonzero hopping couples the two sites and the asymmetrical common local drive reaches both. The eigenvalues by excitation sector are
\[
 \begin{array}{c|ccccc}
 N&0&1&2&3&4\\\hline
 E&0&7/4,9/4&7/2,4,9/2&11/2,13/2&8+\lambda .
 \end{array}
\]
In particular every eigenvalue is simple throughout the family. The spectral graph of $O$ is connected: both $N=1$ eigenvectors couple to the vacuum; both incoming columns of the $N=2$ sector have a nonzero combined projection on each of its three eigenvectors; the map from $N=2$ to $N=3$ has full row rank (already from $|20\rangle,|02\rangle$), and the coupling to $|22\rangle$ is nonzero. These claims also follow by diagonalizing the indicated tridiagonal hopping blocks. For example, in $N=2$ the eigenvectors are proportional to $(1,\pm\sqrt2,1)$ and $(1,0,-1)$ in order $|20\rangle,|11\rangle,|02\rangle$, and the two incoming columns are proportional to $(\sqrt2,2,0)$ and $(0,1,2\sqrt2)$ before the harmless change of basis in $N=1$. Thus any matrix commuting with $H_\lambda$ and $O$ is a scalar: it is diagonal in the simple energy basis and constant along all graph edges. There is no uncoupled spectator label or inaccessible common block. Varying $\lambda$ changes the actual energy spectrum, not just its basis.

\begin{theorem}[Exact correlation order in the fixed family]
For the complete non-time-ordered vacuum records
\[
 G_j^{(\lambda)}(t_1,\ldots,t_j)
 =\langle g|O_\lambda(t_1)\cdots O_\lambda(t_j)|g\rangle,qquad
 O_\lambda(t)=e^{iH_\lambda t}Oe^{-iH_\lambda t},
\]
every $j\le7$ agrees identically for every $\lambda\in[0,1]$ and every real time tuple. For distinct $\lambda$ the eighth-order record differs. Thus order eight is sufficient and necessary for identification within this one-parameter family, with the same fixed size and drive.
\end{theorem}
\begin{proof}
Number conservation of $H_\lambda$ implies that each $O_\lambda(t)$ changes $N$ by $\pm1$. In a product of $j$ operators returning from and to the vacuum, each path has maximal excitation at most $\lfloor j/2\rfloor$. For $j\le7$ no path visits $N=4$, and all lower blocks of the physical Hamiltonian and all their links are identical. This proves equality for all independent times; the coincident-time formula below is used only for a separating witness, not to infer full equality. In particular the even four- and six-point records match, independently of the parity-forced vanishing odd orders.

For four times equal to $t$ and four to zero, the record is $\langle g|O^4 e^{-iH_\lambda t}O^4|g\rangle$. Spectral grouping of its actual frequency coefficients gives the following exact weights, along with the two-point weights:
\begin{center}
\begin{tabular}{c|r|r}
Energy & $|\langle E|O|g\rangle|^2$ & $|\langle E|O^4|g\rangle|^2$\\\hline
$0$ & 0 &5625\\
$7/4$ & $1/2$ &0\\
$9/4$ & $9/2$ &0\\
$7/2$ &0&$441/2$\\
$4$ &0&2025\\
$9/2$ &0&$47961/2$\\
$11/2,13/2$ &0&0\\
$8+\lambda$ &0&2304
\end{tabular}
\end{center}
The last weight also follows directly: four raising steps of $A_1^\dagger+2A_2^\dagger$ on the vacuum give $48|22\rangle$. Thus the first distinct record has difference $2304e^{-8it}(e^{-i\lambda t}-e^{-i\lambda' t})$. The top frequency identifies $\lambda$ from the exact record on any open time interval. This proves the cutoff for the stated family, not for the space of all two-local qutrit Hamiltonians.
\end{proof}

\section{Actual finite control and readout-limited costs}
Use a fixed real smooth bump $f$ of integral one, supported in $(0,1)$, and a positive duration $\epsilon$ chosen sufficiently small and then held fixed independently of the drive area $\alpha$. A programmed pulse is $u(t)=\alpha f(t/\epsilon)/\epsilon$ acting by $H_\lambda+u(t)O$. The waveform has finite support and smooth Fourier decay; it is not asserted to have a strictly compact frequency band. Use fixed waiting interval $t_0=\pi/8$. For the converse allow any real drive multiplying this same $O$ with $\int|u|\le2\alpha$ and total duration at most $T_*=t_0+2\epsilon+1$. Each call prepares the vacuum independently and ends in a terminal POVM; classical past-dependent choices of drive and readout are allowed under a deterministic hard budget, not quantum memory across calls. We seek the fixed pair $\lambda=0,1$.

\begin{theorem}[Optimal bounded-drive cost]
For fixed two-sided error below $1/2$, the minimum independent-call count is $\Theta(\alpha^{-8})$ as $\alpha\downarrow0$. A single finite pulse, free wait and fixed local product readout achieve it.
\end{theorem}
\begin{proof}
As a calculational guide first take the impulsive limit, in which the state after one pulse and a wait is $e^{-iH_\lambda t_0}e^{-i\alpha O}|g\rangle$. This is not the implemented pulse. Its top-state amplitude difference for $\lambda=1$ minus $0$ begins at
\[
 \frac{48}{4!}(e^{-9it_0}-e^{-8it_0})\alpha^4
 =2(1-e^{-i\pi/8})\alpha^4 .
\]
Indeed reaching the top needs four drive interactions; reaching a lower final excitation sector after visiting the top needs more. These statements apply to the actual time-ordered expansions as well. Choose the fixed local product projector onto
\[
 |b\rangle=\frac{|0\rangle+|2\rangle}{\sqrt2}\otimes
           \frac{|0\rangle+|2\rangle}{\sqrt2}.
\]
This requires only two local basis measurements and coincidence of their specified outcomes. The vacuum and top overlap with $b$ are both $1/2$. Consequently the leading probability-difference coefficient in the impulsive expression is $1-\cos(\pi/8)>0$, with both probabilities tending to $1/4$. This is an ordinary final probability, not direct access to an eighth-order amplitude or an arbitrary reset.

For the actual pulse, in scaled time the finite-dimensional evolution is generated by $\epsilon H_\lambda+\alpha f(s)O$. Duhamel gives convergence to $e^{-i\alpha O}$ uniformly on every compact complex $\alpha$ disc as $\epsilon\downarrow0$, since only a bounded $\epsilon H_\lambda$ is added. The Taylor coefficients converge by Cauchy's integral formula (the probability on real $\alpha$ has analytic extension by conjugating the amplitude coefficients). Therefore there is a fixed positive $\epsilon$, common to both models, with actual coefficient bounded away from zero. Picking it once establishes $\Theta(\alpha^4)$ exact probability difference for this finite pulse and wait, at small $\alpha$. Sample-mean concentration gives $O(\alpha^{-8})$ trials.

For any permitted schedule, expand in the interaction picture of $H_\lambda$. The amplitude in $N=4$ at any intermediate time needs at least four drive insertions. Since $\|O(t)\|=\|O\|$ and the accumulated absolute area is at most $2\alpha$, the Dyson bound
\[
 \|P_{22}\psi_\lambda(t)\|\le \sum_{k\ge4}(2\alpha\|O\|)^k/k!=O(\alpha^4)
\]
holds uniformly. The two exact controlled Schr\"odinger evolutions differ in their drift only by $P_{22}$. Duhamel in the physical picture gives $\|\psi_1(T)-\psi_0(T)\|\le T_* C\alpha^4$. Thus for normalized pure outputs $|\langle\psi_0|\psi_1\rangle|\ge1-C'\alpha^8$. For any terminal POVM with laws $p,q$, their classical affinity $\sum_x\sqrt{p_xq_x}$ is at least this absolute overlap, by Cauchy--Schwarz for each effect and the triangle inequality. For every adaptive classical policy, backward induction over histories gives transcript affinity at least $(1-C'\alpha^8)^n$ under the hard cap $n$ (unused calls may be padded). Total variation is at most the square root of one minus squared affinity. Fixed two-sided error below $1/2$ requires strictly positive total variation, hence $n=\Omega(\alpha^{-8})$. Random settings and arbitrary terminal POVMs are included; no coherent inter-call protocol is covered.
\end{proof}

There is a different rate for one particular laboratory return-bit protocol, in the same physical family. Use the positive pulse, wait $t_0$, then an identical negative pulse of area $-\alpha$ and one ground-return test. In the impulsive coefficient limit its return amplitude is $\langle g|e^{i\alpha O}e^{-iH_\lambda t_0}e^{-i\alpha O}|g\rangle$, the sum of phases weighted by populations after the first pulse. The top population begins at $4\alpha^8$, so the leading return-probability difference coefficient (1 minus 0 model) equals $8(1-\cos(\pi/8))>0$. The shared leading failure coefficient is
\[
 2\sum_{E=7/4,9/4}w_E[1-\cos(E t_0)]>0,qquad (w_{7/4},w_{9/4})=(1/2,9/2).
\]
The time-ordered return amplitude for actual finite pulses can differ only through paths visiting the top and coming back, requiring at least eight drive insertions. Coefficient continuity as above therefore lets us choose the same sufficiently small fixed $\epsilon$ for both protocols, with finite pulses and actual probability gap $\Theta(\alpha^8)$, common failure $\Theta(\alpha^2)$. For this return bit, per-call relative entropy is $O(\alpha^{16}/\alpha^2)=O(\alpha^{14})$ by the Bernoulli chi-square bound. Data processing gives the lower bound $\Omega(\alpha^{-14})$ calls; estimating the probability to order $\alpha^8$ using variance $O(\alpha^2/n)$ and a midpoint gives $O(\alpha^{-14})$. This is sharp for the specified echo/return-bit experiment, not a lower bound for all possible return-only designs. The difference of exponents expresses a readout limitation, not a change in the physical pair.

The coupled dimer gives a fixed-scale comparison in which the first distinct non-time-ordered correlation is eighth order but a phase-sensitive terminal probability distinguishes at fourth order in the drive. Higher-order records in general do not automatically imply a given driven response; the actual ordered propagator and terminal observable are what convert the resource difference to a measurable signal here. The port-scattering example of equal monochromatic input columns \cite{ports} is a different contract (finite same-color wave packets need not be identical). The oscillator and closed dimer results above likewise use distinct physical systems, not a claim that their spectral measures coincide. The new sharp count requires the shared finite dimer, fixed vacuum, bounded total area and duration, and fresh calls. It does not claim arbitrary local-dimension matching depth, controllability, global response uniqueness, or an experimental implementation.

\input{randomized.tex}
\input{gain_density.tex}
\section{Scope}
The calibrations are the actual vacuum line, common energy cutoff and common pulse; no additional nonlinear data are supplied to the harmonic comparator for free. The result exhibits a finite-resource route to distinguish exact two-point spectral twins by an accessible finite-model nonlinear drive. The complete spectral twin uses an untruncated oscillator and the actual linear position force. The earlier second-moment filtered and sharp intermediate-duration trial results remain confined to the stated three-level comparison. The gain-robust theorem enlarges the Gaussian comparison to arbitrary positive common gain and allows independently uncertain but stable relative ratios. It uses the long-pulse limit followed by weak area; it does not establish the joint shrinking-area or shrinking-detuning limit for the full model. No all-protocol optimal observation duration, relativistic field theory, or device-specific claim is established.
\section*{AI disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}

%% file: gain.tex
\section{Unknown pulse gain: the calibration boundary}
We now retain the untruncated model and its same real force,
but allow uncertain amplitude. The two programmed pulse areas
are \(\kappa\) and \(2\kappa\). The first actual area in a
target run is \(z=G\kappa\) for an unknown fixed
\(G\in[G_-,G_+]\subset(0,\infty)\); the second is \(rz\),
where \(r\in[2-\eta,2+\eta]\) is also fixed across trials.
The same ratio interval applies to the Gaussian model, but its
ratio and absolute gain may differ from those of the target.
We allow \emph{any} positive common Gaussian gain.
This strengthens the null for separation; alias claims will
use this enlarged null, not a bounded Gaussian gain prior.
The waveform is otherwise unchanged. The carrier, envelope,
readout and the spectral match are precisely those of the
full-space experiment already defined.

\subsection{An exact Gaussian identity and the anharmonic exponent}
At every finite \(g,T\) the complete spectral twin has return
\(P_F(z)=\exp(-A_{g,T}z^2)\), where \(A_{g,T}\ge0\)
is the exact squared-displacement coefficient from Section 4.
Along the long-pulse paths in that section,
\(A_{g,T}\to1/2\), so it is positive for sufficiently small
\(g\) on any such path. For any pair strictly inside \((0,1)^2\),
define
\[
 R(P_1,P_2)=\sqrt{\frac{\log P_2}{\log P_1}}.
\]
A Gaussian with free positive gain and allowed ratio matches the
two probabilities exactly if and only if
\(R(P_1,P_2)\in[2-\eta,2+\eta]\).
Indeed choose the first actual area
\(\sqrt{-\log P_1/A_{g,T}}\) and the ratio \(R\).
A single nontrivial return can always be matched in this null.
At exact calibrated ratio two, every Gaussian pair obeys
\(P_2=P_1^4\), irrespective of its absolute gain or spectral
coefficient. For example, compare a single return bit at the
second setting with the product of four independent return
bits at the first. Their difference is an observable bounded
statistic of exactly zero Gaussian mean.

For \(g\downarrow0,T\to\infty,gT\to\xi>0\), including infinity,
let \(P_\xi(z)\) denote the true limiting untruncated return and
put \(d_\xi(z)=-\log P_\xi(z)\).
The fixed-amplitude convergence in Section 4 is uniform over
bounded intervals of actual amplitude, including the gain
interval: at fixed \(N\) all generator and residual estimates
use the supremum of \(|z|\), and the top-leakage Dyson tail is
bounded using this same supremum, before taking \(N\to\infty\).
The primitive estimate on the finite block is likewise uniform.
This justifies using the entire compact target family in the
limiting experiment, without a physical cutoff.

The absolutely convergent path expansion in Section 4 gives,
for fixed \(\xi>0\),
\begin{equation}
 d_\xi(z)=\tfrac12z^2+I_\xi z^4+O(z^6),
 \qquad
 I_\xi=I(3\xi)>0,\quad I_\infty=1/24 .
 \label{eq:gainlog}
\end{equation}
Here \(I\) is precisely the ordered integral of
\(1-\cos(\delta(s_3-s_2))\) from Section 3. In the harmonic
link limit \(q_0^2q_1^2=1/2\), canceled by the factor two
when taking the probability. Thus \(I_\xi\) is the actual
fourth-order logarithmic coefficient with the stated time
ordering, not a fourth cumulant of an integrated observable.
The infinite-resolution formula
\(-\log\cos^2(z/\sqrt2)\) gives the same coefficient at infinity.
The factorial bounds for the limiting ladder also justify
termwise amplitude derivatives of the analytic expansion
near zero, uniformly in \(\xi\); \(I_\xi\) stays bounded below
for \(\xi\ge\xi_0>0\) by continuity, strict positivity and the
limit at infinity. Hence \(d_\xi(z),d_\xi'(z)>0\) at small positive
\(z\). For exact ratio two,
\(\log P_\xi(2z)-4\log P_\xi(z)=-12I_\xi z^4+O(z^6)<0\).

\subsection{Sharp threshold and exact alias}
Define the amplification seen by the two-return experiment,
\[
 R_\xi(z,r)=\sqrt{d_\xi(rz)/d_\xi(z)}
 =r\{1+I_\xi(r^2-1)z^2+O(z^4)\}.
\]
The differentiable expansion shows that for sufficiently small
positive \(z\) and \(r\) near two, \(R_\xi(z,r)>r\) and it is
strictly increasing in each argument: the derivative in \(r\)
is \(1+O(z^2)\), and that in \(z\) is
\(2r I_\xi(r^2-1)z+O(z^3)>0\).

\begin{theorem}
Fix \(\xi>0\), including \(\infty\), and the declared positive,
compact target gain interval. For small fixed \(\kappa>0\)
there is a unique small ratio uncertainty \(\eta_*(\kappa)\)
solving
\begin{equation}
 R_\xi(G_-\kappa,2-\eta_*)=2+\eta_*,
 \qquad
 \eta_*(\kappa)=3 I_\xi G_-^2\kappa^2+O(\kappa^4).
 \label{eq:gainthreshold}
\end{equation}
In the limiting two-return experiment, for \(\eta<\eta_*\) the
target and enlarged Gaussian null are separated; for
\(\eta\ge\eta_*\) an exact pair alias exists (within a fixed small
neighborhood of ratio two). With strict inequalities, these
statements hold also for the actual untruncated physical returns
sufficiently far along the specified \(g,T\) path, holding
\(\kappa,\eta\) fixed. At fixed margin
\(\eta=c\kappa^2\), \(0\le c<3I_\xi G_-^2\), the optimal
number of independent preparations for fixed worst-case error
below \(1/2\) is of order \(\kappa^{-6}\) in the limiting
experiment as \(\kappa\downarrow0\).
\end{theorem}

\begin{proof}
The least effective ratio attainable by any target is
\(R_\xi(G_-\kappa,2-\eta)\), which exceeds \(2-\eta\).
If it exceeds \(2+\eta\) the target family is separated from
the Gaussian ratio interval; otherwise this very target is
exactly matched by a Gaussian with positive gain and its
effective ratio. The left side minus the right side of
\eqref{eq:gainthreshold} decreases strictly with \(\eta\),
is positive at zero and becomes negative at a sufficiently
large multiple of \(\kappa^2\). Expansion gives the stated
critical coefficient. The equality case is a statement in
the limit; strict margins yield the asserted finite-path
results by uniform convergence over the compact target family
and the exact Gaussian pair characterization. In particular
above the threshold the target used in the proof has effective
ratio strictly inside the Gaussian interval, so its actual
finite pair can be matched, not just approached.
Any data-driven choice between the two settings has identical
record laws for that pair, no matter how many trials it uses.

For the sample bound at a strict margin let
\(U=(2+\eta)^2\). The minimum target effective ratio exceeds
\(2+\eta\) by order \(\kappa^2\), and its first log loss is of
order \(\kappa^2\), uniformly in target gain. Therefore
\[
 P_1^U-P_2\ge C\kappa^4
 \quad\text{on the target},\qquad P_1^U-P_2\le0
 \quad\text{on the Gaussian null}.
\]
Both target failure probabilities are of order \(\kappa^2\).
For a uniform test against arbitrary Gaussian gains, first
filter on the empirical first failure probability, accepting
for further target testing only in
\([a\kappa^2/2,2b\kappa^2]\), where the true target first failure
always belongs to \([a\kappa^2,b\kappa^2]\) for constants
\(0<a<b\). Gaussian first failures outside
\([a\kappa^2/4,4b\kappa^2]\) incorrectly pass this filter
with probability tending to zero at \(N=C'\kappa^{-6}\):
for small failures use binomial variance, for larger ones the
distance to the filter is at least half the mean failure.
Inside this enlarged band, both null failure probabilities
are \(O(\kappa^2)\), since the null ratio is bounded.
Empirical probabilities at both settings then have variances
\(O(\kappa^2/N)\), also under every target. The map
\(x\mapsto x^U\) on \([0,1]\) has Lipschitz constant \(U=O(1)\),
so Chebyshev bounds give the required accuracy
\(O(\kappa^4)\) with arbitrarily small fixed error for
\(N=O(\kappa^{-6})\). Compare the estimated signed gap to half
the lower target gap.

For the converse choose target gain \(G_-\) and ratio
\(2-\eta\). Match its first probability by choosing the
Gaussian gain and take Gaussian ratio \(2+\eta\). At the
second setting the return gap is \(O(\kappa^4)\) and both
failure probabilities are \(\Theta(\kappa^2)\).
The Bernoulli relative entropy is bounded by squared probability
gap divided by the null variance, hence is \(O(\kappa^6)\).
For any past-dependent choice between the two settings under
a deterministic cap of \(N\) trials, the chain rule bounds
total relative entropy by \(O(N\kappa^6)\) (early stopping
can be padded by deterministic extra data). Pinsker's
inequality gives the matching necessity \(N=\Omega(\kappa^{-6})\).
This is the rare-failure rate, not the less efficient estimate
obtained by bounding a Bernoulli variance by one.
\end{proof}

The trial asymptotic just proved takes the long-pulse limit
before decreasing \(\kappa\). For finite \(g,T\) it gives the
same power in an iterated limit, or if approximation errors
are small relative to the probability gap and failures.
It does not assert a uniform joint vanishing-amplitude limit.

\subsection{Scale of the calibration requirement}
To illustrate with the exact resolved-limit formula (not an
apparatus specification), set \(G_-=0.8,G_+=1.2\).
The table shows the solution of \eqref{eq:gainthreshold},
expressed also as fractional error relative to the nominal
ratio two. The last two columns use exact ratio two and
the first-return-matched Gaussian with target gain \(G_-\).
The necessary trial number at worst-case error 5\% is at least
\(1.62/D_{\rm KL}(\operatorname{Bern}(P_2)\Vert
\operatorname{Bern}(P_1^4))\), by the same transcript bound
and Pinsker. Rounded values are illustrative evaluations,
not an interval certificate or an experimental upper bound.
\begin{center}
\small
\begin{tabular}{c|r|r|r|r}
\(\kappa\)&\(\eta_*\)&\(100\eta_*/2\)&return gap&necessary trials\\
\hline
0.1&0.0008015&0.0401\%&\(2.03\cdot10^{-5}\)&\(9.88\cdot10^7\)\\
0.2&0.0032240&0.1612\%&\(3.17\cdot10^{-4}\)&\(1.54\cdot10^6\)\\
0.3&0.0073227&0.3661\%&\(1.54\cdot10^{-3}\)&\(1.34\cdot10^5\)
\end{tabular}
\end{center}
A nonzero nonlinear contrast can thus be an expensive
discriminator even in the ideal oscillator experiment.
The two-setting test requires proportional actual waveforms
apart from the declared static ratio uncertainty.
It does not claim immunity to amplitude-dependent waveform
distortion, detector offset, uncontrolled gain changes between
trials, or an uncalibrated true carrier.

%% file: spampulse.tex
\section{Uncalibrated affine return readout}\label{sec:spam}
We retain the full oscillator, spectral twin, envelope and carrier of
Section 4, with accurately proportional programmed areas but unknown
absolute gain. We now remove precise knowledge of the terminal
binary detector. A report of return has actual probability
$a+bP$ when the true ground-return probability is $P$.
The parameters are fixed throughout a run and may differ between
hypotheses; this is a classical two-outcome misclassification channel,
not arbitrary errors in state preparation or waveform. For specificity use
the same admissible detector domain for both models,
\[
  a\ge1/10,\qquad b\ge1/5,\qquad a+b\le9/10 .
\]
The upper proof needs only a uniform positive contrast and valid
probabilities. The lower bounds use interior detector pairs in this
domain, and need not hold for a much tighter calibrated prior.
Related self-consistent tomography studies more general measurement
and gate errors \cite{gst}; we do not perform tomography here.
The exponential identity below is a one-exponential special case
of classical Prony fitting \cite{prony}. The new question is its
resolution and necessity for this particular physical discrimination
problem, including the remaining gain nuisance.

Let the programmed area be $\kappa\sqrt u$ with $u\in[0,3]$.
The target uses true area $z\sqrt u$, with $z=G\kappa$ and
$G\in[G_-,G_+]\subset(0,\infty)$ as before. In the resolved
long-pulse limit $gT\to\infty$, its report law and the enlarged
Gaussian null are
\[
 Q(u)=a+b\cos^2(z\sqrt{u/2}),\qquad
 Q_F(u)=a_F+b_F e^{-v u},\qquad v>0 .
\]
The exponent $v$ is free because the Gaussian has free positive common gain.
These laws are for fixed detector parameters and gain. All calls reset
the original vacuum. The hard trial count bounds all trials, including
zero-area calibration. Independent reports are conditionally Bernoulli
given the chosen area.

\begin{theorem}[Exact settings and trial cost with an unknown affine detector]
In the resolved experiment and for sufficiently small $\kappa>0$,
four predetermined exact probability settings suffice, while three or fewer
do not suffice even for a deterministic adaptive exact-query decision
rule. At a fixed two-sided worst-case error below $1/2$, the optimal
independent hard trial count is $\Theta(\kappa^{-12})$,
including competing randomized or adaptive choices of $u\in[0,3]$.
The same count and exact-setting statements hold for limiting
finite detunings $\xi=gT$ sufficiently large (for the fixed envelope).
The trial bounds also hold in the iterated full physical long-pulse
limit followed by weak area, or with uniform absolute response
errors at most a sufficiently small multiple of $\kappa^6$.
The randomized exact-query case is treated separately in Section~\ref{sec:randomized}.
\end{theorem}
\begin{proof}
In the resolved model the loss before readout expands as
\[
  1-P(z\sqrt u)=A z^2u+B z^4u^2+C z^6u^3+O(z^8),
 \qquad (A,B,C)=(1/2,-1/12,1/180).
\]
The error and its first two $u$ derivatives are uniform on $[0,3]$,
including $u=0$, by the power series in $z^2u$.
In particular the coefficient
$D=6AC-4B^2=-1/90$ is nonzero and negative.

For four fixed queries $u=j$, $j=0,1,2,3$, set $d_j=Q(j)-Q(j+1)$,
$j=0,1,2$. Under every allowed Gaussian null, the differences form a
geometric progression $b_F(1-e^{-v})e^{-vj}$. Consequently
$\mathcal K=d_0d_2-d_1^2=0$ for every null independently of its detector
and gain. For the true oscillator
\[
 d_j=b\{Az^2+B(2j+1)z^4+C(3j^2+3j+1)z^6+O(z^8)\},
 \qquad
 \mathcal K=b^2 Dz^8+O(z^{10}).
\]
Thus $\mathcal K<0$ uniformly over the compact gain and detector domain.
This is an invariant of actual return reports, not a cumulant inferred
from inaccessible observables.

For the statistical upper bound note that the target differences are
uniformly $O(\kappa^2)$ and $|\mathcal K|\ge c\kappa^8$. If a vector of
four means with zero $\mathcal K$ were within $\ell^\infty$ distance
$\epsilon\kappa^6$ of a target vector, its differences would change
by at most $2\epsilon\kappa^6$. Directly multiplying gives a
$\mathcal K$ change of at most $C\epsilon\kappa^8$, impossible
for sufficiently small constant $\epsilon>0$. Therefore the target
is separated by at least $c'\kappa^6$ from the entire zero set
in four-mean space. Estimate all four means to error below a quarter
of that distance, then test distance to the zero set at half the
guaranteed gap. Hoeffding's inequality and the union bound yield the
specified fixed error with $O(\kappa^{-12})$ independent total trials,
without knowing the nuisance values or excluding large Gaussian gains.

For necessity of a fourth deterministic exact query, fix the target
detector $(a,b)=(2/5,2/5)$ and any allowed fixed $G$. Suppose
three distinct locations $u_1<u_2<u_3$ were read, all in $[0,3]$.
Let $f(u)=-Q'(u)>0$ at small $z$.
The derivative expansion gives
\[
  -\frac{f'(u)}{f(u)}=v_*+O(z^4),
  \qquad v_*=-2Bz^2/A=z^2/3 .
\]
Write $R_f$ for the ratio of the averages of $f$ on
$[u_1,u_2]$ and $[u_2,u_3]$, respectively, and $R(v)$ for that ratio
with $f(u)=e^{-vu}$. For $x\in[u_1,u_2]$ and
$y\in[u_2,u_3]$, integration of $-(\log f)'$ bounds $f(x)/f(y)$
between $e^{(v_*-C_0z^4)(y-x)}$ and
$e^{(v_*+C_0z^4)(y-x)}$. Integrating the resulting cross-product
inequalities over both intervals proves
\[
  R(v_*-C_0z^4)\le R_f\le R(v_*+C_0z^4).
\]
For clarity, $R_f\ge R(v_-)$ follows by integrating
$f(x)e^{-v_- y}\ge e^{-v_-x} f(y)$, and the upper follows
by reversing the sign with $v_+$. The function $R(v)$ is
continuous strictly increasing: its logarithmic derivative is the
exponentially weighted mean of $u$ on the second interval minus that
on the first, strictly positive for distinct locations.
Thus a positive $v=v_*+O(z^4)$ matches the secant ratio, uniformly
even for nearby locations. Fit the first secant and first value via
\[
 b_F=\frac{Q(u_1)-Q(u_2)}{e^{-vu_1}-e^{-vu_2}},\qquad
 a_F=Q(u_1)-b_F e^{-vu_1}.
\]
The ratio equality ensures the third value is then exact.
Uniform integration of both derivatives gives
$b_F=b(A^2/(-2B))+O(z^2)=3b/2+O(z^2)$
and $a_F=a+b-b_F+O(z^2)=a-b/2+O(z^2)$.
For the chosen target these approach $(a_F,b_F)=(1/5,3/5)$,
strictly interior in the same detector domain, including its
sum constraint. The corresponding Gaussian comparator is therefore
admissible with free common gain. Fewer distinct locations can be
augmented to three, so they also admit a matching null.
In a deterministic adaptive rule, run the given rule on the chosen
fixed target, then take the null matching its resulting at-most-three
locations. The exact equal means force the identical sequence of
query choices and decision under that null. This rules out all such
deterministic adaptive decisions, including discontinuous policies.

For the full statistical converse choose the same fixed target and
a Gaussian with $v=v_*=z^2/3$,
$b_F=3b/2$, and $a_F=a-b/2$.
These constants match $Q(0)$ and both the $z^2u$ and
$z^4u^2$ coefficients for every $u\in[0,3]$.
All means are in the common interior probability interval, and the
uniform difference is $O(\kappa^6)$. Therefore the per-call KL divergence
of the true Bernoulli report against that fixed null is
$O(\kappa^{12})$, uniformly over the entire allowed area interval.
For any randomized adaptive choice of locations, apply the conditional
KL chain rule (including the common selection rule) and pad any unused
calls under the hard budget. The full transcript divergence is at most
$C n\kappa^{12}$ after at most $n$ calls. Its two-sided decision error
cannot be bounded by a fixed constant strictly below $1/2$ unless
$n=\Omega(\kappa^{-12})$, by Pinsker's inequality. This lower does
not rely on matching a null after seeing the random design.

To extend to sufficiently large finite limiting $\xi$, define
$A_\xi,B_\xi,C_\xi$ as the coefficients of the actual limiting
ladder return loss. They converge to $A,B,C$ as $\xi\to\infty$:
each fixed ordered path coefficient is an oscillatory integral,
and the resolved-phase decoupling on its finite support removes
all higher links. Equivalently, the uniform finite-ladder primitive
estimate applies on a bounded complex area disc for each fixed
finite ladder; finite coefficients require only finitely many
links. The factorial bound of Section 4 gives a uniform remainder
with the first two $u$ derivatives by the even power series.
Hence for all large enough $\xi$ we still have $A_\xi>0$,
$B_\xi<0$, $6A_\xi C_\xi-4B_\xi^2<0$ bounded away from zero,
and $A_\xi^2/(-2B_\xi)$ close to $3/2$.
Repeating the argument with these coefficients proves the same
claims; the matched-series null uses the fitted
$b_F=b A_\xi^2/(-2B_\xi)$ and $a_F=a+b-b_F$.
No claim of a nonzero sixth-order invariant for every $\xi>0$ follows.

Finally actual finite $(g,T)$ return probabilities converge uniformly
on the compact target area interval in the iterated limit of Section 4.
The full Gaussian response is exactly $e^{-A_{g,T}G_F^2\kappa^2 u}$, with $A_{g,T}>0$ eventually,
so any selected $v>0$ is realizable by a positive $G_F$.
For fixed $\kappa$ sufficiently far along the path, true response
error is as small as required relative to $\kappa^6$;
the separated mean vectors and the matched-series trial converse
then survive up to constants. This makes a uniform-in-weak-area
error condition explicit; the original iterated convergence alone
does not promise that condition along an arbitrary joint path.
Exact three-query necessity was proved for the limiting response,
not asserted uniformly over arbitrary clustered settings at finite
$(g,T)$.
\end{proof}

The contrast from the fourth-order calibrated return test is now
absorbed by unknown detector contrast and gain. Resolving the resulting
sixth-order discrepancy with genuinely interior binary report probabilities
costs the inverse twelfth power of weak area, instead of the earlier
inverse sixth power with a calibrated detector. Four settings are exact
sufficiency for the declared nuisance; adding more weak-area settings
under the same area cap does not improve the minimax trial exponent.
This is not a general SPAM theorem: we fixed the prepared vacuum,
excluded ratio uncertainty here, and did not claim lower bounds for
readout with calibrated ancillary detector states, other quantum
measurements, or larger pulses.

\paragraph{Illustrative necessary counts.}
In the resolved model set $G=1$ and take the explicit two admissible
detectors from the converse. For $0<\kappa\le0.3$ and $u\le3$,
the alternating Taylor series for the loss functions give
\[
 |Q(u)-Q_F(u)|\le\frac25\left(
  \frac{(\kappa^2u)^3}{270}
  +\left[\frac1{5040}+\frac1{1296}\right](\kappa^2u)^4
 \right)\le 0.044\kappa^6 .
\]
Both report means lie in $[0.1,0.9]$. A test with both errors at
most $0.05$ must have total variation at least $0.9$ on this pair,
so Pinsker and KL chain yield the explicit lower bound
\[n\ge\frac{1.62(0.09)}{0.044^2\kappa^{12}}>75\kappa^{-12}.\]
At $\kappa=0.1,0.2,0.3$ this means respectively more than
$7.5\cdot10^{13}$, $1.8\cdot10^{10}$ and $1.4\cdot10^8$ calls.
These are necessary counts in the chosen ideal model with deliberately
uncalibrated interior detector parameters, not actual apparatus
calibrations or upper bounds. This obstruction suggests calibrating the
detector rather than increasing the number of weak pulses indefinitely.

%% file: randomized.tex
\section{Randomized exact settings: the role of the gain prior}
\label{sec:randomized}
We resolve the exact-query gap in the preceding affine-detector
experiment. This is an exact probability oracle, not a
finite-sample binary report. The unknown gain and detector
are fixed before the random seed, and the same physical model
is used throughout. The question is whether a privately
randomized adaptive choice of at most three weak area settings
can eliminate the exact-query obstruction. Randomized
information can have quite different complexity from fixed-design
information in other problems \cite{knu}; the argument below
uses the actual physical response families and a seed-independent
pair of priors.

\begin{theorem}[Continuous gain uncertainty]\label{thm:random}
In the resolved full oscillator experiment of
Section~\ref{sec:spam}, suppose $G_-<G_+$ are fixed positive
bounds, and retain the common affine detector domain and
arbitrary positive Gaussian gain. Uniformly over all
measurable adaptive randomized exact-query policies using
at most three $u\in[0,3]$ readings, there are two priors
on the respective admissible models, chosen independently
of the policy and its seed, whose joint seed-and-transcript
laws have total variation $O(\kappa^2)$ as $\kappa\downarrow0$.
Consequently the minimax worst-case error (maximum of the
two error types) tends to $1/2$ for at most three exact
readings. For every fixed desired error strictly below $1/2$
and sufficiently small $\kappa$, four readings are necessary
and sufficient, even allowing arbitrary private randomization
and adaptive selection. The same statement holds for each
sufficiently large fixed finite limiting detuning $\xi$ of
the actual prior oscillator analysis. No statistical shot
noise is used in this lower bound.
\end{theorem}
\begin{proof}
Write $w=G^2$, and for the resolved model put
$A=1/2$, $B=-1/12$, $d=-B/A>0$, $\lambda=2d$.
For a fixed limiting detuning use $A_\xi,B_\xi$ instead,
with $d>0,\lambda>0$. Define canonical coordinates
$r_0=a+b$, $q=b A w>0$ for the oscillator. Choose the
Gaussian nuisance parameters to correspond to the same
coordinates by $v=\lambda w\kappa^2$,
$b_F=q/(\lambda w)$, $a_F=r_0-b_F$.
Thus both responses are exactly of the form
\[
   Q_h(u)=r_0+\kappa^2 q F_h(w,u),\qquad h\in\{T,F\},
\]
where
\[
 F_T(w,u)=\frac{P(\kappa\sqrt{wu})-1}{A w\kappa^2},
 \qquad F_F(w,u)=
           \frac{e^{-\lambda w\kappa^2u}-1}{\lambda w\kappa^2}.
\]
Here $T$ denotes the true return family and $F$ the Gaussian
family (the function $P$ is the true limiting return).
The earlier even area expansion implies
\[
    F_h(w,u)=-u+d\kappa^2 w u^2+O(\kappa^4).
    \tag{R.1}
\]
This holds uniformly for $u\in[0,3]$, and $w$ in any fixed
compact positive interval, with up to two $u$ derivatives
and one $w$ derivative, including the mixed derivatives
needed below. In the resolved case it follows by the explicit
entire expressions; at fixed limiting $\xi$ it follows by
the factorial even area series and its termwise derivatives.
No derivative of a querying policy is used.

Choose a small fixed closed rectangular box in $(r_0,q,w)$
around $(4/5,(2/5)A w_0,w_0)$ with $w_0$ strictly inside
$[G_-^2,G_+^2]$. In this box the true detector is admissible
with margin; the Gaussian detector is also admissible with
margin, since at the center its resolved values are
$(a_F,b_F)=(1/5,3/5)$ and the coefficient ratio remains
close for the stated finite detunings. The Gaussian gain
is allowed freely and realizes the positive $v$.
Let the priors in both models be the pushforwards of the
same uniform law on that canonical box. They are chosen
before any seed or query choice, and have a fixed positive
dimension in all three coordinates.

We may replace repeated exact queries by cached replies
and pad any stopped policy to three distinct locations by
a deterministic measurable choice of unused points.
The original transcript is a function of this augmented
one, so it suffices to bound the latter. Freeze a private
seed. Let $u_1$ be the first chosen location, $r$ its raw
reply, $u_2=u_2(r)$ the next distinct location, and define
$s=(Q_h(u_2)-r)/(\kappa^2(u_2-u_1))$.
At fixed $r,s$, the third location $u_3$ is a fixed function
of the first two raw observations (the first two settings
are already fixed). In these fibers put
\[
 U_h(w)=[u_1,u_2]F_h(w,\cdot),\qquad
 V_h(w)=\kappa^{-2}[u_1,u_2,u_3]F_h(w,\cdot),\qquad
 H_h(w)=V_h(w)/U_h(w).
\]
The divided differences are in their usual Newton form;
their integral representations as averages of the corresponding
derivatives make the error bounds from (R.1) uniform even
as locations cluster arbitrarily closely. In particular
\[
 U_h=-1+O(\kappa^2),\quad
 V_h=d w+O(\kappa^2),\quad
 H_h=-d w+O(\kappa^2)
\]
in $C^1$ in $w$, uniformly over all distinct locations,
in whatever order they are taken. Thus $U_h$ is uniformly
separated from zero and $H'_h$ is uniformly negative.

The triangular coordinate change from the original box
to $(r,s,w)$ is justified successively by one-dimensional
changes of variables: at fixed $(q,w)$ the first response
is a translation of $r_0$, and then at fixed $(r,w)$,
$s=q U_h(w)$ is a nonzero linear transformation of $q$.
Its joint density is the uniform box density divided by
$|U_h(w)|$, times the indicator that the reconstructed
coordinates lie in the box. This disintegration is valid
for merely measurable adaptive policies by Fubini; we did
not differentiate the potentially discontinuous choice
$u_2(r)$.

At fixed $(r,s)$, transport the true coordinate $w$
to the Gaussian coordinate $w'$ by the exact equality
$H_F(w')=H_T(w)$. The expansion and uniform derivative
bound ensure that $w'=w+O(\kappa^2)$ and that its
fiber derivative is $H'_T(w)/H'_F(w')=1+O(\kappa^2)$.
This is an injective map of the interior fiber by strict
monotonicity. The reconstructed
$q'=s/U_F(w')$ and
$r'_0=r-\kappa^2 q'F_F(w',u_1)$ differ from the
original coordinates by $O(\kappa^2)$, uniformly.
Consequently discarding a thin boundary layer of width
$C\kappa^2$ in the true canonical box leaves prior mass
$1-O(\kappa^2)$, whose transported points all belong
to the Gaussian box. The change-of-variables density
ratio is $1+O(\kappa^2)$: the respective density
factors $|U_h|^{-1}$ and the fiber derivative each
satisfy that estimate. All constants are uniform in the
chosen queries and seed, and the monotone inverse is
measurable in the fixed observations.

The third raw report is, by Newton interpolation,
\[
  r+\kappa^2(u_3-u_1)s+
    \kappa^4(u_3-u_1)(u_3-u_2)s H_h(w).
\]
It is exactly preserved by the fiber transport; the first
and second reports already agree. Scaling the transported
interior submeasure by $1-O(\kappa^2)$ makes it a
submeasure of the Gaussian prior, of common transcript
mass $1-O(\kappa^2)$. This bounds TV under each seed;
integrating the common seed law yields the augmented
joint TV bound. All constructions are on whole priors
in the original model, not a null chosen after seeing
the actual random design. Equal-prior mean error is at
least $(1-O(\kappa^2))/2$, hence so is worst-case error,
while random guessing gives $1/2$. Four fixed settings
suffice by the preceding theorem and determinant identity.
\end{proof}

\begin{theorem}[A discrete known gain list changes the exact-oracle count]
In the same limiting experiment, suppose instead that the
target gain belongs to a known nonempty at most countable
subset of the fixed positive compact interval, including a
singleton when its absolute gain is known exactly.
The Gaussian gain is still unrestricted and the same
detector nuisance remains. Three privately randomized
exact settings can decide with error zero for each fixed
admissible model, for sufficiently small $\kappa$. For
any fixed target error below $1/2$ two exact readings
remain insufficient at sufficiently small $\kappa$.
The result also holds at each sufficiently large fixed
finite limiting detuning. This is not a finite-precision
or a uniform-over-seeds guarantee.
\end{theorem}
\begin{proof}
Read $u=0,1$. For each allowed target gain the two reports
uniquely determine candidate detector parameters, since
the target return at $u=1$ is strictly below its value
at zero for small $\kappa$ uniformly over the gain
interval. Discard inadmissible candidates. Read a third
independent continuously distributed $u$ in $(1,3)$,
accept the target if any remaining candidate fits the
exact third report. This is a countable union of measurable
equalities. For a true target, its own candidate always fits.
For any fixed Gaussian, each candidate response is a real
analytic function of $u$, and its difference from that
Gaussian is not identically zero: otherwise the nonzero
three-secant determinant at the four fixed settings from
Section~\ref{sec:spam} would vanish. The zero set on
$(1,3)$ has Lebesgue measure zero. Countably many candidates
still give a null set, independently of the first two
fixed reports. Thus the Gaussian is rejected with probability
one under every admissible choice of its parameters.

For the two-reading lower bound restrict the target to any
one attainable gain $w_0$. Repeat the first two transformations
$r,s$ of the continuous-gain proof with this coordinate fixed
in both priors and the Gaussian exponent $\lambda w_0\kappa^2$.
Use a small uniform rectangle in $(r_0,q)$ with interior
detectors as above. At fixed $r$ set
$q'=q U_T(w_0)/U_F(w_0)$ and reconstruct $r'_0$ from $r$.
The displacement is $O(\kappa^2)$ and the conditional
Jacobian is $1+O(\kappa^2)$ uniformly over the second
location, since the first-order divided differences are
bounded away from zero with (R.1). The rectangle boundary
layer has mass $O(\kappa^2)$, and the retained transported
submeasure gives an exact common two-report law with mass
$1-O(\kappa^2)$, including all adaptive seeds as before.
Consequently any such policy's worst-case error tends to
$1/2$. This proof allows the alternative parameters to
differ across the two hypotheses but not across actual
seeds. The three-query upper bound is a special exact
oracle effect: the earlier fixed-G statistical converse
still gives $\Theta(\kappa^{-12})$ independent Bernoulli
calls with the affine detector nuisance. Thus exact
calibration information can save a query type without
saving the weak-pulse counting exponent in this comparison.
\end{proof}

The continuous positive-width gain uncertainty and the countable
known gain list have different exact-oracle requirements despite
the same physical pulse family. The following section resolves general measurable and shrinking gain sets. We do not assert a result for unknown gain ratios or arbitrary jointly varying finite physical durations and weak area.

%% file: gain_density.tex
\section{The width and measure of the gain uncertainty set}
The fixed interval and countable-list extremes above are not the
whole exact-information phenomenon. In particular, the cardinality
or diameter of the gain set need not determine the necessary number
of observations. We now classify all known nonempty Borel sets in
a fixed compact positive range, even when the sets themselves
depend on the weak programmed area. This uses the same exact
probability oracle, the same affine detector domain, and a free
positive Gaussian gain.

Write $w=G^2$ and let $E_\kappa$ denote the allowed target
\emph{squared-gain} set, a nonempty Borel subset of a fixed
interval $[w_-,w_+]\subset(0,\infty)$. Define its maximal
local occupancy at the specified scale by
\[
 \rho_\kappa=\sup_{x\in\mathbb R}
       \frac{|E_\kappa\cap[x,x+\kappa^2]|}{\kappa^2},
\]
where $|\cdot|$ is Lebesgue measure. Let $R_m(E_\kappa)$ be
the infimum, over arbitrary measurable randomized adaptive
policies with at most $m$ exact queries, of maximum worst-case
error over the two physical hypotheses and their respective
allowed gains and detectors.

\begin{theorem}[Local gain occupancy sets the three-query risk]
\label{thm:gain-density}
Uniformly over all such $E_\kappa$, for sufficiently small
$\kappa>0$ there are constants $0<c<C<\infty$ (depending on the
fixed positive compact range and physical limiting response)
such that
\[
 c\rho_\kappa\le R_3(E_\kappa)
                  \le\min\{1/2,C\rho_\kappa\}.
\]
Consequently three readings have vanishing worst-case error if
and only if $\rho_\kappa\to0$. If $E_\kappa$ is a nonempty null
set, three readings give zero error, including uncountable
sets and fixed Cantor-type gain restrictions. Every fixed
positive-measure Borel set gives $R_3\to1/2$.
For a shrinking interval of width $\ell_\kappa$ in squared gain,
the risk has order $\min(1,\ell_\kappa/\kappa^2)$, and tends
to $1/2$ if $\ell_\kappa/\kappa^2\to\infty$.
No exact limiting risk at arbitrary nonzero finite ratios is
asserted. Uniformly in all the nonempty sets,
$R_2\to1/2$, and $R_4=0$ for sufficiently small $\kappa$.
The result holds in the resolved experiment and at each
sufficiently large fixed finite limiting detuning of the
preceding analysis. The same uniform positive compact range
preserves the earlier $\Theta(\kappa^{-12})$ finite-Bernoulli
trial cost at fixed error below $1/2$.
\end{theorem}

\begin{proof}
\par\medskip\noindent\textbf{Three-query upper bound via a swept gain.} 
Use the canonical coordinates and functions from the preceding
section, with $d=-B/A$, $\lambda=2d$ in its notation for
the Taylor coefficients. Set $e_T=C/A$ and $e_F=2d^2/3$,
where $C$ here denotes the cubic loss-series coefficient in
Section~\ref{sec:spam}, not a generic bound constant. The
nonzero determinant coefficient
$6AC-4B^2$ gives $e_T-e_F\ne0$ (negative in the resolved
model). For the finite limiting detunings, use the corresponding
coefficients, having the same nonzero sign for each sufficiently
large fixed detuning. For clarity put $\epsilon=\kappa^2$.
Uniformly on a slightly enlarged compact positive range and
$u\in[0,3]$, the actual canonical functions obey
\[
 F_h(w,u)=-u+d\epsilon w u^2-e_h\epsilon^2w^2u^3
                +O(\epsilon^3).
\]
The remainder has the same order under bounded $u$ and $w$
derivatives used below (in particular mixed derivatives of
the finite divided differences). This follows from the
explicit cosine and exponential expansions, or the
factorially convergent even area series in the finite
detuning case. No physical finite-duration remainder is
being ignored in this exact limiting oracle.

Take deterministic first readings $0,1$ and sample the
third location uniformly on $[2,3]$. The first two values
determine the affine parameters of a target candidate at
each putative $w$, as in the preceding proof. For a fixed
Gaussian, put $w_F=v/(\lambda\epsilon)>0$ in canonical
coordinates. If its three replies match any legal target
at any third location in $[2,3]$, then $w_F=w+O(\epsilon)$
for that putative target. Indeed the secant-ratio comparison
in Section~\ref{sec:spam} forces $v=\lambda w\epsilon+
O(\epsilon^2)$, uniformly for these locations, irrespective
of the Gaussian's original gain or affine nuisance. If
no such fit is possible, its false-accept probability is zero.
Otherwise $w_F$ lies in a fixed slightly enlarged positive
compact interval; enlarge it once more so that all the
following inverses are interior.

Write $U_h=[0,1]F_h$ and
$H_h(w,u)=\epsilon^{-1}[0,1,u]F_h/U_h$.
The third raw reply conditional on the first two is
exactly determined by this ratio, since both secants and
the nonzero first difference are fixed. In these coordinates
the three-match equation reads
$H_T(w,u)=H_F(w_F,u)$. The expansion gives
\[
 H_h(w,u)=-dw+\epsilon w^2[e_h(1+u)-d^2]
                       +O(\epsilon^2),
\]
including its first derivatives in $w,u$.
Hence for every $u\in[2,3]$ the matching target
gain equation has a unique solution $W(u)$ near $w_F$,
uniformly $W(u)=w_F+O(\epsilon)$, by strict monotonicity
and the intermediate value theorem. This solution is
smooth by the implicit function theorem. Moreover
\[
 W'(u)=\epsilon w_F^2(e_T-e_F)/d+O(\epsilon^2),
\]
uniformly. Thus it has a fixed strict sign and magnitude
between $c_1\epsilon$ and $C_1\epsilon$.
This is where the previously measured correlation-order
mismatch controls the size of the swept gain interval;
a mere nonidentical analytic residual would not give the
quantitative scale.

Accept the target if the matching $W(u)$ is in $E_\kappa$
and its fitted detector belongs to the admissible domain.
For arbitrary triples, define this decision by inverting
$H_T$ on the fixed compact target range, rejecting if there
is no solution there (or the first difference is zero);
the inverse of a continuous strictly monotone function
is measurable in the replies and location. Since $E_\kappa$
is Borel, this is a measurable decision without requiring
its enumeration or a finite running-time bound.
Every target fits exactly, so its rejection error is zero.
For each fixed Gaussian its acceptance occurs only on
$W^{-1}(E_\kappa)$, possibly reduced by detector feasibility.
Change variables along the monotone sweep:
\[
 |W^{-1}(E_\kappa)|
 \le(c_1\epsilon)^{-1}|E_\kappa\cap W([2,3])|
 \le C_2\rho_\kappa .
\]
The last interval is of length at most $C_1\epsilon$
and is covered by a fixed number of intervals of length
$\epsilon$. The target gain is never chosen after the
random location. Random guessing gives the alternative
upper bound $1/2$.

\par\medskip\noindent\textbf{Matching order for every varying Borel set.} 
If $\rho_\kappa=0$ the lower bound is immediate. Otherwise
choose an interval $J$ of length $\epsilon$ with
$|E_\kappa\cap J|\ge\rho_\kappa\epsilon/2$.
It intersects the compact range; let $w_c$ be a point
of that intersection. Fix a small rectangle $D$ in
the $(r_0,q)$ coordinates about $(4/5,(2/5)A w_c)$,
with uniform positive side lengths possible in the given
range. The detector admissibility of both canonical
parametrizations holds with fixed strict margin on this
rectangle times a sufficiently small neighborhood of
$w_c$ (as in the preceding section).
Take the true prior uniform on $D\times(E_\kappa\cap J)$;
take the Gaussian prior uniform on $D\times J^+$,
where $J^+$ expands $J$ by $K\epsilon$ on each side,
with a fixed sufficiently large $K$. No Gaussian gain
constraint is imposed, and all these canonical coordinates
remain in the admissible detector domain for small $\kappa$.
Both priors are set independently of any policy or seed.

For an arbitrary at-most-three exact-query policy, first
cache repeats and pad unused calls as in the preceding
proof. At fixed seed and first two coordinates $(r,s)$,
transport $w$ to $w'$ by $H_F(w')=H_T(w)$, using
the divided differences for its actual third setting,
whether or not it clusters with the first two. The
preceding uniform estimates give displacement at most
$K\epsilon$, fiber derivative $1+O(\epsilon)$, and
reconstructed $(r_0',q')-(r_0,q)=O(\epsilon)$.
Discard the $O(\epsilon)$ rectangle boundary fraction
of the true prior; no restriction on the boundary
of $E_\kappa$ is needed, since the Gaussian coordinate
can be anywhere in $J^+$. All remaining transformed
points belong to the Gaussian box. The true density
after transport divided by the Gaussian density is
at most
\[
 (1+O(\epsilon))\frac{|J^+|}{|E_\kappa\cap J|}.
\]
This follows by the same triangular one-dimensional
changes of variables and the fiber Jacobian, valid
for Borel subsets and merely measurable policies.
Multiplying the transported true submeasure by the reciprocal
of this upper factor gives a Gaussian submeasure.
Its mass is at least $c_3\rho_\kappa$, uniformly in
the seed and policy, and all three raw replies are
preserved by the exact Newton expression from Section~
\ref{sec:randomized}. Integrating over the common seed
law still gives this common transcript mass. Thus maximum
risk is at least its half (by the equal-prior Bayes
bound). This proof does not choose the true parameter
after seeing the selected settings.

\par\medskip\noindent\textbf{Fixed positive measure and wide intervals.} 
For a fixed Borel set $E$ of positive measure,
Lebesgue differentiation gives, for each $\eta>0$,
a fixed interval $J_0$ in the positive range with
$|J_0\cap E|\ge(1-\eta)|J_0|$. Choose it sufficiently
small around a density point for the interior detector
rectangle to be valid. The earlier three-query
indistinguishability proof applies to both priors
uniform on $D\times J_0$, with TV $O(\epsilon)$
uniformly over policies. Condition the true prior on
$w\in E$; this changes its prior law, and hence any
transcript law, by at most $\eta$ in TV. The Gaussian
prior remains unchanged and legal. We obtain worst
error at least $(1-\eta-O(\epsilon))/2$; since
$\eta$ is arbitrary this tends to $1/2$. The
uncountable null-set case has already been proved by
the swept gain. If $E_\kappa$ itself is an interval
of width $\ell_\kappa$, then $\rho_\kappa=
\min(1,\ell_\kappa/\epsilon)$. If
$\ell_\kappa\gg\epsilon$, use a uniform interval of
width $\min(\ell_\kappa,\ell_0)$ inside $E_\kappa$
for both priors, for a small fixed $\ell_0>0$.
The rectangle boundary and relative interval
boundary loss in the old transport are
$O(\epsilon+\epsilon/\min(\ell_\kappa,\ell_0))$,
so TV tends to zero uniformly. This proves the stronger
wide-interval conclusion and the rate order for arbitrary
intervals. The two-query lower bound of the preceding
section works uniformly with any selected gain in the
fixed compact range, irrespective of how it depends on
$\kappa$; the same is true of its finite-Bernoulli
lower bound. Four-query separation and its counting
upper bound were already uniform over the entire range.
\end{proof}

This is a calibration-set distinction and a quantitative
exact-oracle information limit. The physical nonlinear
response makes the gain inferred from a Gaussian alternative
sweep through a scale $\kappa^2$ when the third programmed
area is randomized. Set diameter alone is therefore insufficient:
a null-measure set of large diameter and a shrinking interval
can be on opposite sides of the query-count distinction.
At fixed positive measure the converse requires density rather
than an interval contained in the set. As before, none of these
zero-error oracle decisions is a statement about exact physical
realization, finite precision of the detector, or the computational
cost of membership in an arbitrary Borel set.